\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\usepackage{booktabs}
\allowdisplaybreaks

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newcommand{\F}{\mathbb F}
\newcommand{\bits}{\{0,1\}}
\newcommand{\sat}{\operatorname{sat}}
\newcommand{\var}{\operatorname{var}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}

\newcommand{\DNNF}{\operatorname{DNNF}}
\newcommand{\dDNNF}{\operatorname{d\text{-}DNNF}}
\newcommand{\Aff}{\operatorname{Aff}}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf 1}
\newcommand{\wt}{\operatorname{wt}}

\title{d-DNNF is Polynomially Not Closed under Negation}
\author{Prompt Author: Kuldeep S. Meel}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We give an explicit family of Boolean functions whose unrestricted deterministic decomposable negation normal forms are small, while the negations require superpolynomial size.  More precisely, for every sufficiently large power of two $s$ we construct an explicit function $F_s$ on $O(s^6)$ variables such that
\[
  \dDNNF(F_s)\le 2^{32s^2\log_2 s}
  \qquad\text{and}\qquad
  \DNNF(\neg F_s)\ge 2^{10^{-6}s^3}.
\]
The lower bound is against unrestricted DNNF, hence is stronger than needed.  Reindexing by the displayed upper bound yields an explicit family $(f_n)$ on $O((\log n)^3)$ variables with
\[
  \dDNNF(f_n)\le n,
  \qquad
  \dDNNF(\neg f_n)
  \ge n^{\Omega\left(\sqrt{\log n}/(\log\log n)^{3/2}\right)}.
\]
The central device is a common-kernel hardening lemma.  A high-distance linear code supplies one fixed linear subspace, namely $\ker L$, that is simultaneously hard for every balanced partition chosen by every rectangle.  This prevents the usual quantifier exchange in multi-partition rectangle arguments.

The signed set-pair construction and the elementary-symmetric-polynomial estimate are adapted from the recent constant-gadget lifting framework of Pabbaraju, but are rederived here.  The affine-permutation choice used here is deterministic, and the outer code and common-kernel argument are explicit.
\end{abstract}

\medskip
\noindent\textbf{AI note.}
The main result of this paper was proved by GPT~6.2-Sol in one shot, when the author prompted the model with a variation of OpenAI's double cycle cover prompt; the prompt was designed based on feedback from Alexis de Colnet.  The author then used Tex2Lean to formalize the main result.  The Lean formalization is available at \url{https://github.com/kuldeepmeel/dnnfnegation/}.

\tableofcontents

\section{Introduction}\label{sec:intro}

All circuits in the main construction are binary.  The size of a circuit is its number of edges.  The lower bound permits arbitrary fan-in and converts it to binary fan-in with a linear edge loss.  We write $\DNNF(h)$ for the minimum size of an unrestricted decomposable NNF computing $h$, without a determinism requirement, and $\dDNNF(h)$ for the corresponding deterministic minimum.

\begin{theorem}[Size-parametric separation]\label{thm:size-parametric}
For every power of two $s\ge 512$, there is an explicitly defined Boolean function
\[
  F_s:\bits^{N_s}\longrightarrow\bits,
  \qquad N_s<589824s^6,
\]
such that
\begin{align}
  \dDNNF(F_s)&\le 2^{32s^2\log_2 s}, \label{eq:upper-main}\\
  \DNNF(\neg F_s)&\ge
  \frac{1}{256N_s}\left(\frac{103}{101}\right)^{(s^3-s^2+s)/5000}-N_s-1. \label{eq:lower-exact}
\end{align}
In particular,
\[
  \DNNF(\neg F_s)\ge 2^{10^{-6}s^3}.
\]
\end{theorem}

The proof has four components.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.1em]
\item We construct an explicit unambiguous DNF $u_s$ on
$m_s=s^3-s^2+s$ variables.  It has at most $s^2 2^s$ terms, and every term has width at most $4s^2\log_2 s$.
\item We build a weighted Cayley graph on $\F_2^{3m_s}$.  Every edge difference is a $1$-input of a constant-gadget lift of $u_s$, while every independent set has relative size at most
$\eps_s=(101/103)^{m_s/5000}$.
\item We choose an explicit binary linear code of dimension $3m_s$, length $N_s=O(m_s^2)$, and relative distance greater than $4/9$.  Its generator matrix $L_s$ has the property that every set of at least $N_s/3$ columns has rank at least $3m_s-1$.
\item We define $F_s(z)$ by applying the lifted DNF to $L_sz$.  Each DNF term has a small OBDD preimage, and the term preimages remain pairwise contradictory.  For the lower bound, the single set $\ker L_s$ works against all balanced partitions simultaneously.
\end{enumerate}

Section~\ref{sec:normalization} rederives the circuit-to-rectangle implication, including normalization.  Sections~\ref{sec:base}--\ref{sec:code} give the three ingredients.  Sections~\ref{sec:upper} and~\ref{sec:lower} prove the two circuit bounds, and Section~\ref{sec:reindex} obtains the family in the requested indexing.

\section{Normalization and balanced rectangle extraction}\label{sec:normalization}

Let $X$ be a fixed variable set, $|X|=N$.  A circuit is \emph{smooth} if, for every $\vee$-gate $g$, every child $c$ satisfies $\var(c)=\var(g)$.

\begin{lemma}[Normalization]\label{lem:normalization}
Let $C$ be an NNF over $X$ with $e$ edges.  There is an equivalent smooth binary NNF $C^\star$ such that the root syntactically contains every variable of $X$ and
\[
  |C^\star|\le 32N(e+N+1).
\]
If $C$ is decomposable, then $C^\star$ is decomposable.  If $C$ is deterministic, then $C^\star$ is deterministic.
\end{lemma}

\begin{proof}
For every $x\in X$, let $T_x=(x\vee\neg x)$.  Its only $\vee$-gate is deterministic.  If the original root omits variables $Y=X\setminus\var(C)$, replace it by
\[
  C\wedge\bigwedge_{x\in Y}T_x.
\]
The new conjunction is decomposable because its children use pairwise disjoint variable sets.  This adds at most $3N+1$ edges if the tautologies are created as needed.

Binarize every gate.  For an $\wedge$-gate, every grouping of its original children remains decomposable, because unions of disjoint variable sets are disjoint.  For a deterministic $\vee$-gate, divide its children into two groups and replace each group by its disjunction.  The two grouped functions remain contradictory, and recursively every new $\vee$-gate is deterministic.  Binarization at most doubles the current edge count.

It remains to smooth.  For every edge from a child $c$ into a $\vee$-gate $g$, put
\[
  D_{c,g}=\var(g)\setminus\var(c)
\]
and replace $c$ on this edge by a binary decomposable conjunction computing
\[
  c\wedge\bigwedge_{x\in D_{c,g}}T_x.
\]
The wrapper computes the same Boolean function as $c$ and has variable set $\var(g)$.  It is decomposable because $c$ omits every variable in $D_{c,g}$ and the tautologies use distinct single variables.  Replacing a child by an equivalent function preserves contradiction with every other child of $g$, so determinism is preserved.  The new tautology gates are deterministic.

Let $E_b$ be the edge count after root completion, tautology creation, and binarization.  We may bound
\[
  E_b\le 2(e+5N+1).
\]
There are at most $E_b$ edges into $\vee$-gates.  A smoothing wrapper for one edge and $d\le N$ missing variables adds at most $2d$ net edges.  Hence the final edge count is at most
\[
  (2N+1)E_b+2N
  \le 6N(e+5N+1)+2N
  \le 32N(e+N+1).
\]
All transformations preserve the computed function, and the preceding gate-by-gate arguments prove the two syntactic properties.
\end{proof}

A rectangle over a partition $Y\sqcup Z=X$ is a set $A\times B$, where $A\subseteq\bits^Y$ and $B\subseteq\bits^Z$.  It is balanced if $|Y|,|Z|\ge N/3$.

\begin{lemma}[Balanced rectangle extraction]\label{lem:rectangle-extraction}
Let $C$ be a smooth binary DNNF whose root has variable set $X$.  Then $\sat(C)$ has a balanced multi-partition rectangle cover with at most the number of gates of $C$ rectangles.  If $C$ is deterministic, the cover can be chosen disjoint.
\end{lemma}

\begin{proof}
A proof tree rooted at a gate $g$ is obtained by unfolding the DAG, choosing one child at every $\vee$-gate and both children at every $\wedge$-gate.  A proof tree is compatible with an assignment if every literal leaf in it is true and it contains no $\bot$ leaf.  An induction on the circuit proves that $f_g(a)=1$ exactly when there is a compatible proof tree rooted at $g$.

Smoothness and decomposability imply that a compatible proof tree rooted at $g$ contains exactly one literal for each variable in $\var(g)$.  Indeed, smoothness preserves the variable set when an $\vee$-child is selected, and a decomposable binary $\wedge$-gate partitions the parent variable set between its two children.

Fix a root proof tree.  Starting at the root, follow the selected child at an $\vee$-gate and the child with the larger variable set at an $\wedge$-gate, breaking ties by a fixed gate order.  Stop at the first gate $g$ satisfying
\[
  |\var(g)|\le 2N/3.
\]
Such a gate exists because the circuit is acyclic and literals have variable-set size one.  Its predecessor cannot be a smooth $\vee$-gate, since smoothness would preserve the size.  At its $\wedge$-predecessor, $g$ was the larger child, so
\[
  |\var(g)|\ge \frac12|\var(\mathrm{parent}(g))|>N/3.
\]
Thus $\var(g)$ induces a balanced partition.

For each possible stopping gate $g$, define a $g$-context to be a root proof tree whose selected path stops at an occurrence of $g$, with the entire subtree rooted at that occurrence replaced by a hole.  Every literal in this context uses a variable in $X\setminus\var(g)$, and every variable in that complement occurs exactly once.  Let $B_g\subseteq\bits^{X\setminus\var(g)}$ be the set of assignments compatible with some $g$-context.  Then
\[
  R_g:=\sat(g)\times B_g
\]
is a rectangle.  It is contained in $\sat(C)$: given an assignment in the product, take a compatible $g$-context and splice into its hole any compatible proof tree for the chosen assignment to $\var(g)$.  Decomposability ensures that the two parts use disjoint variables.

Every model of $C$ has a compatible proof tree and therefore belongs to the rectangle indexed by its stopping gate.  The rectangles $R_g$ cover $\sat(C)$, and there is at most one per gate.

If $C$ is deterministic, every satisfying assignment has a unique proof tree: at a true $\vee$-gate exactly one child can be true, while every child of a true $\wedge$-gate is true.  The stopping rule is deterministic.  If one assignment belonged to rectangles indexed by two distinct gates, the splicing argument would provide two compatible root proof trees with two distinct stopping gates, contradicting uniqueness.  Hence the cover is disjoint.
\end{proof}

\begin{corollary}[Circuit size upper-bounds cover size]\label{cor:circuit-cover}
If an NNF $C$ with $e$ edges computes a function $h$ on $N$ declared variables and is decomposable, then $h$ has a balanced multi-partition rectangle cover of size at most
\[
  64N(e+N+1).
\]
If $C$ is deterministic, a cover with the same bound can be made disjoint.
\end{corollary}

\begin{proof}
Apply Lemma~\ref{lem:normalization}.  A reachable circuit with $E$ edges has at most $E+1$ gates.  The factor $64$ safely absorbs the $32$ in Lemma~\ref{lem:normalization} and the final additive gate.
\end{proof}

The direction in Corollary~\ref{cor:circuit-cover} is the only direction used below.  The upper bound for $F_s$ will be given by an explicit circuit, not by a rectangle cover.

\section{An explicit unambiguous DNF}\label{sec:base}

Fix a power of two $s\ge 512$.  Put
\[
  b=s(s-1)+1,\qquad k=s/2,
\]
and let
\[
  U=B_1\sqcup\cdots\sqcup B_b,
  \qquad |B_i|=s.
\]
Thus
\[
  m:=|U|=bs=s^3-s^2+s.
\]
Identify every block $B_i$ with the finite field $\F_s$.  Fix a rank bijection
$\operatorname{rk}:\F_s\to[s]$.

Let
\[
  \Aff(s)=\{x\mapsto ax+c:a\in\F_s^\ast,\ c\in\F_s\}.
\]
This group has exactly $s(s-1)=b-1$ elements and is sharply $2$-transitive.  For every $i\in[b]$, fix an explicit bijection
\[
  \psi_i:[b]\setminus\{i\}\longrightarrow\Aff(s).
\]
For an unordered pair $\{i,j\}$, define
\[
  \lambda_i^{\{i,j\}}(x)=\operatorname{rk}(\psi_i(j)(x)),
  \qquad
  \lambda_j^{\{i,j\}}(y)=\operatorname{rk}(\psi_j(i)(y)).
\]
No consistency between the two endpoint permutations is required.

For $S\subseteq B_i$, $|S|=k$, and $j\ne i$, let
\[
  \mu_{i,j}(S)=\min_{x\in S}\lambda_i^{\{i,j\}}(x),
\]
and define the prefix
\[
  A_{i,j}(S)=\{y\in B_j:\lambda_j^{\{i,j\}}(y)\le \mu_{i,j}(S)\}.
\]
Finally, define
\[
  P_{i,S}=S,
  \qquad
  N_{i,S}=(B_i\setminus S)\cup\bigcup_{j\ne i}A_{i,j}(S),
\]
and the term
\[
  \tau_{i,S}(x)=
  \bigwedge_{u\in P_{i,S}}x_u
  \wedge
  \bigwedge_{v\in N_{i,S}}\neg x_v.
\]
The base function is
\[
  u_s(x)=\bigvee_{i=1}^b\ \bigvee_{S\in\binom{B_i}{k}}\tau_{i,S}(x).
\]

\begin{lemma}[Pairwise contradiction]\label{lem:pairwise}
Distinct terms of $u_s$ are contradictory.  Consequently, the displayed DNF is deterministic.
\end{lemma}

\begin{proof}
First take two terms indexed by $(i,S)$ and $(i,S')$ in the same block.  Because $|S|=|S'|$ and $S\ne S'$, an element of $S'\setminus S$ is positive in the second term and belongs to $B_i\setminus S\subseteq N_{i,S}$ in the first.

Now take $i\ne j$.  Let
\[
  a=\mu_{i,j}(S),\qquad c=\mu_{j,i}(S').
\]
If $a\le c$, choose $x\in S$ with $\lambda_i^{\{i,j\}}(x)=a$.  Then
$x\in A_{j,i}(S')$, so $x$ is positive in $\tau_{i,S}$ and negative in $\tau_{j,S'}$.  If $a>c$, the symmetric argument chooses $y\in S'$ with $\lambda_j^{\{i,j\}}(y)=c$ and obtains $y\in A_{i,j}(S)$.  Thus every pair clashes on a literal.
\end{proof}

\begin{lemma}[Explicit width bound]\label{lem:width}
Every term of $u_s$ has width at most
\[
  W_s:=4s^2\log_2 s.
\]
The number of terms is at most
\[
  T_s:=s^2 2^s.
\]
\end{lemma}

\begin{proof}
Fix a half-set $S\subseteq\F_s$ and choose a uniformly random affine permutation $\pi\in\Aff(s)$.  Let
\[
  M(\pi,S)=\min_{x\in S}\operatorname{rk}(\pi(x)).
\]
For $t\in[s]$, let $X_t$ count the points of $\pi(S)$ among the first $t$ ranks.  Sharp $2$-transitivity gives
\[
  \mathbb E[X_t]=t/2,
  \qquad
  \operatorname{Var}(X_t)
  =\frac t4-\frac{t(t-1)}{4(s-1)}\le \frac t4.
\]
For $t\ge1$, Chebyshev's inequality gives
\[
  \Pr[M(\pi,S)>t]=\Pr[X_t=0]
  \le \frac{\operatorname{Var}(X_t)}{(\mathbb E X_t)^2}
  \le \frac1t.
\]
Therefore
\[
  \mathbb E[M(\pi,S)]
  =\sum_{t=0}^{s-1}\Pr[M(\pi,S)>t]
  \le 1+H_{s-1}.
\]
As $j\ne i$ varies, $\psi_i(j)$ runs through every affine permutation exactly once.  Hence, for every fixed $(i,S)$,
\[
  \sum_{j\ne i}\mu_{i,j}(S)
  \le s(s-1)(1+H_{s-1}).
\]
The own-block positive and negative literals contribute exactly $s$, while
$|A_{i,j}(S)|=\mu_{i,j}(S)$.  Thus
\[
  |P_{i,S}|+|N_{i,S}|
  \le s+s(s-1)(1+H_{s-1})
  \le 4s^2\log_2s
\]
for $s\ge4$.  Finally,
\[
  b\binom{s}{s/2}\le s^2 2^s.
\]
\end{proof}

The construction is fully deterministic: finite fields are represented using the lexicographically first irreducible polynomial of the needed degree, the rank order is fixed, and each $\psi_i$ is the lexicographic bijection between the other block indices and pairs $(a,c)\in\F_s^\ast\times\F_s$.

\section{A constant XOR gadget and a sparse-negative-spectrum graph}\label{sec:gadget}

Let $G=\F_2^3$ with standard basis $e_1,e_2,e_3$, and put
\[
  A_0=\{0,e_1,e_2,e_3\}.
\]
Define
\[
  \beta(a)=
  \begin{cases}
  0,&a\in A_0,\\
  1,&a\notin A_0.
  \end{cases}
\]
For $y=(y_u)_{u\in U}\in G^U$, define the gadget lift
\[
  \widetilde u_s(y)=u_s\bigl((\beta(y_u))_{u\in U}\bigr).
\]
Write $r=3m$, so $G^U\cong\F_2^r$.

\subsection{The weighted Cayley graph}

Set $\eta=1/100$.  Define two $8\times8$ matrices, indexed by $G$, by
\[
  W_0(x,y)=
  \begin{cases}
  1,&x+y=0,\\
  \eta,&x+y\in\{e_1,e_2,e_3\},\\
  0,&\text{otherwise},
  \end{cases}
\]
and
\[
  W_1(x,y)=\one[x+y\notin A_0].
\]
Thus
\[
  W_a(x,y)>0\quad\Longleftrightarrow\quad\beta(x+y)=a.
\]
For $i\in[b]$ and $S\in\binom{B_i}{k}$, define
\[
  M_{i,S}=\bigotimes_{u\in U}W_{\one_S(u)},
  \qquad
  M=\sum_{i=1}^b\ \sum_{S\in\binom{B_i}{k}}M_{i,S}.
\]
The matrix $M$ is symmetric and entrywise nonnegative.  Its diagonal is zero because every $S$ is nonempty and $W_1(x,x)=0$.  Every row has the same sum
\[
  d=b\binom{s}{k}4^k\left(\frac{103}{100}\right)^{m-k}.
\]

\begin{lemma}[Support is contained in the lifted $1$-set]\label{lem:support}
For $x,y\in G^U$,
\[
  M(x,y)>0\quad\Longrightarrow\quad \widetilde u_s(x+y)=1.
\]
\end{lemma}

\begin{proof}
If $M_{i,S}(x,y)>0$, then the support equivalence of $W_0,W_1$ gives
\[
  (\beta(x_u+y_u))_{u\in U}=\one_S.
\]
The assignment $\one_S$ satisfies $\tau_{i,S}$: it is one on $S$ and zero on every variable in $N_{i,S}$.  Therefore $u_s(\one_S)=1$.
\end{proof}

\subsection{An elementary symmetric polynomial estimate}

For numbers $z_1,\ldots,z_n$, let $e_k(z_1,\ldots,z_n)$ be the degree-$k$ elementary symmetric polynomial.

\begin{lemma}[Symmetric polynomial bound]\label{lem:sympoly}
Let $n\ge88$, $0\le k\le n/2$, $0\le\ell\le n$, and
$t_1,\ldots,t_\ell\in[-3/5,3/5]$.  Put
\[
  P=\frac{e_k(1^{n-\ell},t_1,\ldots,t_\ell)}{\binom nk}.
\]
Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item if $k\ge n/3$, then $|P|\le(0.88)^\ell$;
\item if $\ell\le n/128$, then $P\ge(0.12)^\ell>0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Set $\theta=3/5$.

For (a), triangle inequality followed by Maclaurin's inequality yields
\begin{align*}
 |P|
 &\le \frac{e_k(1^{n-\ell},|t_1|,\ldots,|t_\ell|)}{\binom nk}\\
 &\le \left(1-(1-\theta)\frac\ell n\right)^k
 \le \exp\left(-(1-\theta)\frac{k\ell}{n}\right)
 \le \exp(-2\ell/15)
 <(0.88)^\ell.
\end{align*}

For (b), first take the boundary case $t_1=\cdots=t_\ell=-\theta$.  Put $q=n-\ell$ and, for $0\le a\le\ell$, write
\[
  (1+z)^q(1-\theta z)^a=\sum_{j\ge0}C_j^{(a)}z^j.
\]
We claim that, for every $1\le j\le k$,
\begin{equation}\label{eq:coef-ratio}
  C_j^{(a)}\ge\frac45 C_{j-1}^{(a)}>0.
\end{equation}
For $j=1$,
\[
  C_1^{(a)}=q-a\theta
  \ge n-\ell-\ell\theta
  \ge 79n/80\ge4/5.
\]
For the induction step, differentiate
\[
  F_a(z)=(1+z)^q(1-\theta z)^a.
\]
The identity
\[
  (1+z)(1-\theta z)F_a'(z)
  =(q-a\theta-\theta(q+a)z)F_a(z)
\]
gives, after comparing the coefficient of $z^j$,
\[
  (j+1)C_{j+1}^{(a)}
  =(q-a\theta-(1-\theta)j)C_j^{(a)}
  -\theta(q+a-j+1)C_{j-1}^{(a)}.
\]
The factor $q+a-j+1$ is positive.  Using the induction hypothesis
$C_{j-1}^{(a)}\le(5/4)C_j^{(a)}$, it is enough to verify
\[
 q-a\theta-(1-\theta)j
 -\frac54\theta(q+a-j+1)
 -\frac{4(j+1)}5\ge0.
\]
Since $q\ge127n/128$, $a\le n/128$, and $j\le n/2-1$, the left-hand side is at least
\[
  \frac n{80}-\frac{11}{10}\ge0.
\]
This proves \eqref{eq:coef-ratio}.

The relation
\[
  C_j^{(a+1)}=C_j^{(a)}-\theta C_{j-1}^{(a)}
\]
and \eqref{eq:coef-ratio} imply
\[
  C_j^{(a+1)}\ge\frac14 C_j^{(a)}
\]
for every $0\le j\le k$.  Iterating from $a=0$ to $a=\ell$ gives
\[
  C_k^{(\ell)}\ge4^{-\ell}\binom{n-\ell}{k}.
\]
Therefore, at the all-negative boundary,
\begin{align*}
 P
 &\ge4^{-\ell}\frac{\binom{n-\ell}{k}}{\binom nk}
 =4^{-\ell}\prod_{p=0}^{\ell-1}\frac{n-k-p}{n-p}\\
 &\ge4^{-\ell}\left(\frac{63}{127}\right)^\ell
 >(0.12)^\ell.
\end{align*}

It remains to show that this boundary is the minimum over the box.  Induct on $k+\ell$.  The cases $k=0$ or $\ell=0$ are immediate.  For $k,\ell\ge1$,
\begin{align*}
 \frac{\partial P}{\partial t_j}
 &=\frac{e_{k-1}(1^{n-\ell},t_1,\ldots,\widehat{t_j},\ldots,t_\ell)}{\binom nk}\\
 &=\frac{k}{n}\cdot
 \frac{e_{k-1}(1^{(n-1)-(\ell-1)},t_1,\ldots,\widehat{t_j},\ldots,t_\ell)}{\binom{n-1}{k-1}}.
\end{align*}
Because $\ell\le n/128$ and $\ell\ge1$, we have $n\ge128$,
$\ell-1\le(n-1)/128$, and $k-1\le(n-1)/2$.  The inductive hypothesis makes every partial derivative positive throughout the box.  Hence the minimum occurs at $t_1=\cdots=t_\ell=-\theta$, where the preceding bound applies.
\end{proof}

\subsection{Fourier spectrum}

For $a\in G$, let $|a|$ be its Hamming weight.  The characters
$\chi_a(x)=(-1)^{a\cdot x}$ diagonalize both $W_0$ and $W_1$.  Their eigenvalues depend only on $t=|a|$ and are
\[
\begin{array}{c|cccc}
 t&0&1&2&3\\ \hline
 c_t\text{ for }W_0&103/100&101/100&99/100&97/100\\
 w_t\text{ for }W_1&4&-2&0&2.
\end{array}
\]
Define
\[
  q_t=\frac{w_t/4}{c_t/(103/100)}.
\]
Then
\[
  q_0=1,\qquad q_1=-\frac{103}{202},\qquad q_2=0,
  \qquad q_3=\frac{103}{194},
\]
so $|q_t|<3/5$ for $t\ne0$.  Also
\[
  0<\frac{c_t}{c_0}\le\rho:=\frac{101}{103}<1
  \qquad(t\ne0).
\]

A frequency vector $\xi=(\xi_u)_{u\in U}\in G^U$ indexes an eigenvector of $M$.  Let
\[
  \ell_i=|\{u\in B_i:\xi_u\ne0\}|,
  \qquad L=\sum_{i=1}^b\ell_i.
\]
The normalized eigenvalue is
\begin{equation}\label{eq:eigen-formula}
  \frac{\lambda_\xi}{d}
  =\left(\prod_{u\in U}\frac{c_{|\xi_u|}}{c_0}\right)
  \frac1b\sum_{i=1}^b P_i,
\end{equation}
where
\[
  P_i=\frac{e_k\bigl((q_{|\xi_u|})_{u\in B_i}\bigr)}{\binom sk}
  =\frac{e_k(1^{s-\ell_i},t_{i,1},\ldots,t_{i,\ell_i})}{\binom sk}
\]
with every $t_{i,j}\in[-3/5,3/5]$.

\begin{lemma}[Negative eigenvalues have large frequency support]\label{lem:large-support}
If $\lambda_\xi<0$, then
\[
  L>m/5000.
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:sympoly},
\[
  |P_i|\le(0.88)^{\ell_i},
  \qquad
  \ell_i\le s/128\Longrightarrow P_i\ge(0.12)^{\ell_i}>0.
\]
Call a block bad if $\ell_i>s/128$ and good otherwise.  If at least $b/2$ blocks are bad, then
\[
  L>\frac b2\frac{s}{128}=m/256>m/5000.
\]
Otherwise, let $G_0>b/2$ be the number of good blocks and let
$L_G$ be their total frequency support.  Jensen's inequality gives
\[
  \sum_{i\text{ good}}P_i
  \ge G_0(0.12)^{L_G/G_0}.
\]
The bad contribution has magnitude less than
\[
  \frac b2(0.88)^{s/128}.
\]
If $\sum_iP_i<0$, then, because $G_0>b/2$,
\[
  (0.12)^{L_G/G_0}<(0.88)^{s/128}.
\]
Taking logarithms gives
\[
  \frac{L_G}{G_0}>
  \frac{s\log(1/0.88)}{128\log(1/0.12)}
  >\frac{s}{2500}.
\]
Hence $L\ge L_G>bs/5000=m/5000$.  The prefactor in
\eqref{eq:eigen-formula} is positive, so $\lambda_\xi<0$ indeed implies
$\sum_iP_i<0$.
\end{proof}

\begin{theorem}[Spectral independent-set bound]\label{thm:spectral}
Let
\[
  \eps_s=\left(\frac{101}{103}\right)^{m/5000}.
\]
Then
\[
  \lambda_{\min}(M)\ge-d\eps_s.
\]
Consequently, every independent set in the support graph of $M$ has size at most
\[
  \eps_s 2^r.
\]
\end{theorem}

\begin{proof}
If $\lambda_\xi<0$, Lemma~\ref{lem:large-support} and
\eqref{eq:eigen-formula} give
\[
  \frac{\lambda_\xi}{d}
  \ge-\prod_{u\in U}\frac{c_{|\xi_u|}}{c_0}
  \ge-\rho^L
  \ge-\rho^{m/5000}.
\]
Nonnegative eigenvalues satisfy the same lower bound trivially.

For the independent-set conclusion, let $I$ be independent, let
$\delta=|I|/2^r$, and decompose
\[
  \one_I=\delta\one+v,
  \qquad v\perp\one.
\]
Then $\|v\|^2=\delta(1-\delta)2^r$.  Since $M$ is zero on $I\times I$ and every row sums to $d$,
\[
  v^TMv=-\delta^2 2^r d.
\]
On the other hand,
\[
  v^TMv\ge-d\eps_s\|v\|^2
  =-d\eps_s\delta(1-\delta)2^r.
\]
Thus $\delta\le\eps_s/(1+\eps_s)\le\eps_s$.
\end{proof}

\section{An explicit high-distance outer code}\label{sec:code}

Recall $r=3m$.  Let $Q=2^t$ be the smallest power of two satisfying
\[
  Q\ge128r.
\]
Then $Q<256r$.  Put $K=\lceil r/t\rceil$ and fix a linear injection
\[
  \iota:\F_2^r\hookrightarrow\F_Q^K.
\]
For $a\in\F_2^r$, write
\[
  \iota(a)=(a_0,\ldots,a_{K-1})
\]
and define
\[
  p_a(X)=\sum_{j=0}^{K-1}a_jX^j\in\F_Q[X].
\]
Fix the standard polynomial-basis identification of $\F_Q$ with
$\F_2^t$, and let $\langle\cdot,\cdot\rangle$ be the ordinary binary
dot product in that basis.  The binary codeword $C(a)$ has coordinates
indexed by $(\alpha,\gamma)\in\F_Q\times(\F_Q\setminus\{0\})$ and is
defined by
\[
  C(a)_{\alpha,\gamma}
  =\langle\gamma,p_a(\alpha)\rangle.
\]
Its length is
\[
  N:=Q(Q-1)<(256r)^2<589824s^6.
\]

\begin{lemma}[Distance]\label{lem:distance}
The map $a\mapsto C(a)$ is an injective binary linear code of dimension $r$ and relative distance greater than $127/256$, hence greater than $4/9$.
\end{lemma}

\begin{proof}
The construction is linear.  If $a\ne0$, then $p_a$ is a nonzero polynomial of degree at most $K-1<r\le Q/128$, so it has fewer than $Q/128$ roots in $\F_Q$.  For every $\alpha$ with $p_a(\alpha)\ne0$, the map
\[
  \gamma\longmapsto\langle\gamma,p_a(\alpha)\rangle
\]
is a nonzero linear functional on the $t$-dimensional $\F_2$-space $\F_Q$.  It therefore takes the value one on exactly $Q/2$ elements, all of which are nonzero.  Hence
\[
  \wt(C(a))>
  \left(Q-\frac Q{128}\right)\frac Q2.
\]
Dividing by $Q(Q-1)$ gives relative weight greater than
$127Q/(256(Q-1))>127/256$.  In particular, every nonzero message has a nonzero codeword, so the map is injective.
\end{proof}

Let $L\in\F_2^{r\times N}$ be a generator matrix: $C(a)=a^TL$.
For a set $S\subseteq[N]$, write $L_S$ for the columns indexed by $S$.

\begin{lemma}[Every large column set has codimension at most one]\label{lem:rank}
For every $S\subseteq[N]$ with $|S|\ge N/3$,
\[
  \rank L_S\ge r-1.
\]
\end{lemma}

\begin{proof}
Suppose $\rank L_S\le r-2$.  Then there are linearly independent
$a,b\in\F_2^r$ such that both $a^TL_S$ and $b^TL_S$ are zero.  The three nonzero codewords
\[
  C(a),\qquad C(b),\qquad C(a+b)
\]
all vanish on $S$.  At every coordinate, the total number of ones among their three bits is either zero or two.  Therefore
\[
  |\operatorname{supp}C(a)\cup\operatorname{supp}C(b)|
  =\frac{\wt(C(a))+\wt(C(b))+\wt(C(a+b))}{2}
  >\frac{3(4N/9)}2=\frac{2N}{3}.
\]
But this union is contained in $[N]\setminus S$, whose size is at most $2N/3$, a contradiction.
\end{proof}

All objects in this section are explicit.  One may represent $\F_Q$ using the lexicographically first irreducible degree-$t$ polynomial over $\F_2$, use the standard polynomial basis, and take $\iota$ to place the $r$ message bits into the first $r$ binary coordinates of $\F_Q^K$.

\section{The explicit function and its small d-DNNF}\label{sec:upper}

Identify $\F_2^r$ with $G^U$ in the natural blockwise way.  For
$z\in\F_2^N$, define
\begin{equation}\label{eq:def-F}
  F_s(z)=\widetilde u_s(Lz)
  =u_s\bigl((\beta((Lz)_u))_{u\in U}\bigr).
\end{equation}

\begin{lemma}[Preimage of one term]\label{lem:term-obdd}
Let $\tau$ be a term of $u_s$ of width $w$.  The predicate
\[
  z\longmapsto \tau\bigl((\beta((Lz)_u))_{u\in U}\bigr)
\]
has a binary d-DNNF of at most $6N2^{3w}+2$ edges.
\end{lemma}

\begin{proof}
Let $D$ be the set of base coordinates mentioned by $\tau$, so $|D|=w$.  The predicate depends only on the $3w$ linear output bits of $Lz$ indexed by the gadget coordinates in $D$.  Read $z_1,\ldots,z_N$ in order and maintain the current partial sum in $\F_2^{3w}$.  This gives a layered OBDD of width at most $2^{3w}$.

Explicitly, if $c_j\in\F_2^{3w}$ is the restriction of column $j$ of $L$, define terminal gates $G_{N+1,v}$ to be $\top$ or $\bot$ according to whether the completed sum $v$ satisfies the required $\beta$-conditions.  For $j=N,\ldots,1$, put
\[
  G_{j,v}=
  (\neg z_j\wedge G_{j+1,v})
  \vee
  (z_j\wedge G_{j+1,v+c_j}).
\]
At each $\wedge$-gate, the literal $z_j$ is disjoint from the suffix variables of the other child, so the gate is decomposable.  At each $\vee$-gate, the two children are contradictory because one contains $z_j$ and the other $\neg z_j$.  Thus the construction is a d-DNNF gate by gate.  There are at most $N2^{3w}$ nonterminal states and six incident edges per state.
\end{proof}

\begin{theorem}[Upper bound]\label{thm:upper}
The function $F_s$ has a binary d-DNNF with at most
\[
  2^{32s^2\log_2s}
\]
edges.
\end{theorem}

\begin{proof}
Build the circuit from Lemma~\ref{lem:term-obdd} for every term of $u_s$ and join their roots by a binary $\vee$-tree.  Lemma~\ref{lem:pairwise} says that distinct base terms are contradictory.  Taking preimages under the same map preserves contradiction: no $z$ can map to an assignment satisfying two base terms.  Hence every gate in the top $\vee$-tree is deterministic.  All internal gates of each term circuit were already verified in Lemma~\ref{lem:term-obdd}.

Using Lemma~\ref{lem:width}, the edge count is at most
\[
  8NT_s2^{3W_s}.
\]
Now
\[
  N<589824s^6<2^{20}s^6,
  \qquad T_s\le s^22^s,
  \qquad 3W_s\le12s^2\log_2s.
\]
For $s\ge512$, these inequalities imply
\[
  \log_2(8NT_s2^{3W_s})
  \le32s^2\log_2s.
\]
\end{proof}

This upper bound is a direct circuit construction.  No converse from rectangle covers is used.

\section{The common-kernel lower bound}\label{sec:lower}

Let
\[
  \mathcal K=\ker L\subseteq\F_2^N.
\]
For every $z\in\mathcal K$, $Lz=0$, so every gadget output is
$\beta(0)=0$.  Since every term of $u_s$ has a nonempty positive part,
$u_s(0^m)=0$.  Therefore
\begin{equation}\label{eq:kernel-zero}
  \mathcal K\subseteq F_s^{-1}(0)=\sat(\neg F_s).
\end{equation}

The next lemma contains the simultaneous multi-partition argument.

\begin{lemma}[One rectangle captures little of the common kernel]\label{lem:kernel-rectangle}
For every balanced partition $S\sqcup T=[N]$ and every rectangle
$R=A\times B\subseteq F_s^{-1}(0)$ over that partition,
\[
  |R\cap\mathcal K|\le4\eps_s|\mathcal K|,
  \qquad
  \eps_s=\left(\frac{101}{103}\right)^{m/5000}.
\]
\end{lemma}

\begin{proof}
Let
\[
  U_S=\im L_S,\qquad U_T=\im L_T,
  \qquad W_{S,T}=U_S\cap U_T.
\]
Since $|S|,|T|\ge N/3$, Lemma~\ref{lem:rank} gives
$\dim U_S,\dim U_T\ge r-1$.  As $U_S+U_T=\im L=\F_2^r$,
\[
  \dim W_{S,T}\ge(r-1)+(r-1)-r=r-2.
\]

For $z\in\mathcal K$, define
\[
  \phi_{S,T}(z)=L_Sz_S=L_Tz_T\in W_{S,T}.
\]
The equality follows from $L_Sz_S+L_Tz_T=Lz=0$.  The map is onto: if
$w\in W_{S,T}$, choose $a$ and $b$ on the two sides with
$L_Sa=w=L_Tb$; then $(a,b)\in\mathcal K$ and maps to $w$.

We claim that $I:=\phi_{S,T}(R\cap\mathcal K)$ is independent in the support graph of $M$.  Take $z,z'\in R\cap\mathcal K$.  Since $R$ is a rectangle, the cross assignment
\[
  y=(z_S,z'_T)
\]
also belongs to $R$, and therefore $F_s(y)=0$.  On the other hand,
\[
  Ly=L_Sz_S+L_Tz'_T
  =\phi_{S,T}(z)+\phi_{S,T}(z').
\]
If $M(\phi_{S,T}(z),\phi_{S,T}(z'))>0$, Lemma~\ref{lem:support} would imply
\[
  F_s(y)=\widetilde u_s(Ly)=1,
\]
a contradiction.  Thus $I$ is independent.

Theorem~\ref{thm:spectral} gives $|I|\le\eps_s2^r$.  Every fiber of the surjective linear map
$\phi_{S,T}:\mathcal K\to W_{S,T}$ has size
$|\mathcal K|/|W_{S,T}|$.  Since $|W_{S,T}|\ge2^{r-2}$,
\[
  |R\cap\mathcal K|
  \le |I|\frac{|\mathcal K|}{|W_{S,T}|}
  \le \eps_s2^r\frac{|\mathcal K|}{2^{r-2}}
  =4\eps_s|\mathcal K|.
\]
\end{proof}

The quantifier order in Lemma~\ref{lem:kernel-rectangle} is
\[
  \forall(S,T)\text{ balanced}\quad
  \forall R\text{ over }(S,T),
\]
and the set $\mathcal K$ is fixed before either quantifier.  Only the linear projection $\phi_{S,T}$ changes with the partition.

\begin{corollary}[Multi-partition cover lower bound]\label{cor:cover-lower}
Every balanced multi-partition rectangle cover of $F_s^{-1}(0)$ has at least
\[
  \frac{1}{4\eps_s}
  =\frac14\left(\frac{103}{101}\right)^{m/5000}
\]
rectangles.  The conclusion holds even when the cover is not disjoint.
\end{corollary}

\begin{proof}
Let $\mathcal R$ be any such cover.  By \eqref{eq:kernel-zero}, it covers
$\mathcal K$.  Lemma~\ref{lem:kernel-rectangle} applies separately to every rectangle, regardless of the partition chosen by that rectangle.  Therefore
\[
  |\mathcal K|
  \le\sum_{R\in\mathcal R}|R\cap\mathcal K|
  \le4\eps_s|\mathcal R|\,|\mathcal K|.
\]
Cancel $|\mathcal K|$.
\end{proof}

\begin{theorem}[Unrestricted DNNF lower bound]\label{thm:lower}
Every DNNF computing $\neg F_s$ has at least
\[
  \frac{1}{256N}\left(\frac{103}{101}\right)^{m/5000}-N-1
\]
edges.
\end{theorem}

\begin{proof}
Let $C$ have $e$ edges.  Corollary~\ref{cor:circuit-cover} gives a balanced multi-partition rectangle cover of $F_s^{-1}(0)$ with at most
$64N(e+N+1)$ rectangles.  Corollary~\ref{cor:cover-lower} therefore yields
\[
  64N(e+N+1)
  \ge\frac14\left(\frac{103}{101}\right)^{m/5000}.
\]
Rearranging proves the displayed bound.
\end{proof}

For completeness, the numerical simplification in Theorem~\ref{thm:size-parametric} follows as follows.  For $s\ge512$,
\[
  \log_2(103/101)>0.028,
  \qquad m=s^3-s^2+s>0.998s^3,
  \qquad \log_2N<20+6\log_2s.
\]
Consequently, if
\[
  A=\frac{1}{256N}\left(\frac{103}{101}\right)^{m/5000},
\]
then
\[
  \log_2A\ge2\cdot10^{-6}s^3,
  \qquad
  \log_2(N+1)\le10^{-6}s^3.
\]
Thus $A-N-1\ge2^{10^{-6}s^3}$.

\section{Reindexing to the target family}\label{sec:reindex}

For powers of two $s\ge512$, define
\[
  n_s=2^{32s^2\log_2s}.
\]
For every integer $n\ge n_{512}$, let $s(n)$ be the largest power of two $s$ satisfying $n_s\le n$, and define
\[
  f_n=F_{s(n)}.
\]
For the finitely many smaller $n$, define $f_n$ arbitrarily, for example as the constant false function on one variable.

\begin{corollary}[Target theorem]\label{cor:target}
The family $(f_n)$ is explicit, is defined on at most $18(\log_2n)^3$ variables for all sufficiently large $n$, and satisfies
\[
  \dDNNF(f_n)\le n
\]
and
\[
  \dDNNF(\neg f_n)
  \ge n^{\Omega\left(\sqrt{\log n}/(\log\log n)^{3/2}\right)}
  =n^{\omega(1)}.
\]
More explicitly, writing $s=s(n)$,
\[
  \dDNNF(\neg f_n)
  \ge n^{\,s/(128\cdot10^6(\log_2s+1))}.
\]
\end{corollary}

\begin{proof}
The upper bound is immediate from Theorem~\ref{thm:upper} and $n_s\le n$.  The variable bound follows from
\[
  N_s<589824s^6
  \quad\text{and}\quad
  \log_2n\ge32s^2\log_2s\ge32s^2,
\]
which give $N_s<18(\log_2n)^3$.

By maximality of $s$,
\[
  n<n_{2s}
  =2^{32(2s)^2\log_2(2s)}
  =2^{128s^2(\log_2s+1)}.
\]
Theorem~\ref{thm:lower} gives
\[
  \dDNNF(\neg f_n)\ge2^{10^{-6}s^3}.
\]
Combining the last two displays yields
\[
  \frac{\log \dDNNF(\neg f_n)}{\log n}
  \ge\frac{s}{128\cdot10^6(\log_2s+1)}.
\]
This tends to infinity.  Since
$s=\Theta(\sqrt{\log n/\log\log n})$, the stated asymptotic exponent follows.
\end{proof}

This is not a padding comparison: before reindexing, Theorem~\ref{thm:size-parametric} already says that an explicit d-DNNF of size
$S_s=2^{32s^2\log_2s}$ computes $F_s$, while every DNNF for its negation has size
\[
  S_s^{\Omega(s/\log s)}.
\]
The reindexing only expresses this direct circuit-size separation in the notation of the target statement.  No dummy variables are added, and $F_s$ and $\neg F_s$ use exactly the same variable set.

\section{Conclusion}

The family $(f_n)$ of Corollary~\ref{cor:target} satisfies the requested separation for unrestricted d-DNNF.  In fact, the negation lower bound holds for unrestricted DNNF.  The multi-partition obstacle is removed by the outer code: every balanced partition has two almost-full-rank side images, whose large intersection turns the fixed kernel $\ker L$ into a diagonal-like hard set for that partition.  Because the kernel itself does not depend on the partition, the argument survives a cover in which every rectangle selects its own partition.


\begin{thebibliography}{9}

\bibitem{BCMS16}
S. Bova, F. Capelli, S. Mengel, and F. Slivovsky.
\newblock Knowledge compilation meets communication complexity.
\newblock In \emph{Proceedings of IJCAI 2016}, pages 1008--1014, 2016.

\bibitem{DM02}
A. Darwiche and P. Marquis.
\newblock A knowledge compilation map.
\newblock \emph{Journal of Artificial Intelligence Research}, 17:229--264, 2002.

\bibitem{Pab26}
C. Pabbaraju.
\newblock Optimal unambiguous DNFs and Alon--Saks--Seymour.
\newblock arXiv:2608.02533, 2026.

\end{thebibliography}
\end{document}